\documentclass[11pt,a4paper]{article}
\usepackage{amsmath,amssymb,amsthm,booktabs,geometry,microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Hard-budget certification of extreme squeezing with an unknown axis},pdfauthor={Lin Tao}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\KL}{\mathop{\mathrm{KL}}}
\newcommand{\TV}{\mathop{\mathrm{TV}}}
\newcommand{\E}{\mathbb E}
\newcommand{\Pp}{\mathbb P}
\newcommand{\ind}{\mathbf 1}
\newcommand{\RR}{\mathbb R}
\title{Hard-budget certification of extreme squeezing\\ with an unknown axis:\\ exponential versus linear paired-homodyne trial cost}
\author{Lin Tao\\Independent Researcher, Shanghai, China\\\small \href{mailto:teller.lin@outlook.com}{teller.lin@outlook.com}\\\small ORCID: \href{https://orcid.org/0009-0004-1291-515X}{0009-0004-1291-515X}}
\date{27 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We determine the asymptotic minimax number of paired homodyne trials required to certify a centered squeezed Gaussian state with known squeezing strength $r$, known fixed nonzero imperfect efficiency, and an unknown fixed squeezing axis. Each trial measures one signal quadrature and an independent, exactly matched vacuum reference with an arbitrary common positive predictable gain. The null consists of all fixed centered classical Gaussian covariances, without an energy bound. For any fixed nontrivial pair of error probabilities, the minimum deterministic hard cap is $\Theta(e^r)$ for predetermined angles and $\Theta(r)$ for adaptive angles as $r\to\infty$. A held-out grid construction avoids a growing multiple-testing penalty. An adaptive fractional-moment contraction avoids a growing stagewise confidence penalty. For the lower bounds we use the full raw data at unit gain; the adaptive bound uses an auxiliary likelihood-height and component observation to obtain an exactly uniform nested-interval posterior under a legal classical null, followed by a trajectory hitting bound and stopped joint relative entropy. This is an order theorem for the specified measurement contract, not a claim of optimal leading constants, general quantum measurement optimality, or apparatus feasibility.
\end{abstract}

\section{Introduction}
A squeezed ellipse can have variance below vacuum only in a narrow angular region when its orthogonal variance is very large. With fixed imperfect loss, this region has width of order $e^{-r}$ at squeezing strength $r$. A phase grid must resolve that width, but an angle-dependent noisy search is not automatically a statistical certification: scanning many angles can introduce false positives, and an unknown gain can mimic a noise-power reduction in separately calibrated readings. An exactly matched reference permits a gain-invariant test. The question here is whether choosing subsequent homodyne angles from previous readings changes the unavoidable total number of paired trials, under a hard rather than expected budget.

Adaptive phase estimation has a substantial precedent. Olivares and Paris \cite{olivares} study Bayesian precision with squeezed probes, including two-step adjustment of squeezing and/or the local oscillator. Monras \cite{monras} studies phase sensitivity and adaptive local measurements for pure Gaussian states. Rodr\'iguez-Garc\'ia and Becerra \cite{rodriguez} establish asymptotically quantum-optimal adaptive phase estimation on a restricted phase interval using homodyne measurements and extend the range using heterodyne measurements. These works concern parameter precision and its asymptotic limits, not a worst-axis fixed-error composite-null certification problem with arbitrary gain at each pair and a fixed known $r$ that tends to infinity. Photonic state certification by Aolita et al.\ \cite{aolita} addresses fidelity to specified target states, with a different hypothesis and resource model. The results below do not compare Fisher-information or quantum Cram\'er--Rao constants, and do not assert exhaustive literature priority.

Our two upper bounds deliberately reserve fresh data for the final vacuum-floor test. The adaptive lower bound is more delicate: an angle selected from earlier readings can be highly correlated with the unknown axis, so averaging a fixed-angle relative entropy over an initially uniform axis is not valid along an adaptive trajectory. We prove a localization barrier using a more informative auxiliary experiment only under the null, then compare the original raw-data laws away from the narrow region of strong distinguishability.

\section{Experiment and minimax statement}
Use physical vacuum covariance $I_2/2$ and let angles be in $\RR/\pi\mathbb Z$. Fix $0<\eta_{\min}\le 1/2$, and known efficiency $\eta\in[\eta_{\min},1-\eta_{\min}]$. The attenuator sends covariance $\Sigma$ to $\eta\Sigma+(1-\eta)I_2/2$. The alternative is the input covariance $R_\phi\operatorname{diag}(e^{-2r},e^{2r})R_\phi^\top/2$, where $R_\phi$ is a planar rotation, $r>0$ is known, and $\phi$ is fixed and unknown. Define normalized (twice physical) variances
\begin{align}
a&=1-\eta+\eta e^{-2r}, & B&=1-\eta+\eta e^{2r},\\
D&=B-a=\eta(e^{2r}-e^{-2r}), &\epsilon&=\sqrt{a/D},\\
d(\theta,\phi)&=\min_{k\in\mathbb Z}|\theta-\phi+k\pi|, &v_1(\theta,\phi)&=a+D\sin^2 d(\theta,\phi).
\end{align}
The null comprises every fixed centered classical Gaussian input, that is, $\Sigma\succeq I_2/2$ (a Gaussian mixture of coherent states, permitting degenerate displacement covariance). Its normalized detector variance $v(\theta)$ is at least one at each angle; there is no upper covariance bound. A particular legal null, used below, has preloss covariance $R_\phi\operatorname{diag}(1,e^{2r})R_\phi^\top/2$. Its normalized detector variance is
\begin{equation}\label{eq:null}
v_0(\theta,\phi)=1+(B-1)\sin^2 d,\qquad v_0-v_1=(1-a)\cos^2 d.
\end{equation}
It is a single fixed state for each $r,\phi$, not an angle-dependent null.

In one trial, an angle $\theta$ is chosen and two independent fresh centered Gaussian samples are taken: signal with physical variance $v(\theta)/2$ and vacuum reference with variance $1/2$. Both are multiplied by the same strictly positive gain, predictable before the fresh pair; it can vary arbitrarily between pairs and depend on earlier data. There are no bounds on gain, but it is exactly common to the two outcomes. Samples are independent innovations conditional on state, chosen angle, and past. The exact unit-gain experiment is admissible. Multiplying both raw unit-gain outputs by $\sqrt 2$ gives independent $X\sim N(0,v)$ and $Z_{\rm ref}\sim N(0,1)$. Upper bounds use the ratio of the observed outputs
\begin{equation}\label{eq:ratio}
W=|X/Z_{\rm ref}|\ \stackrel{\rm law}{=}\ \sqrt v\,|C|,\qquad F_v(t)=\frac{2}{\pi}\arctan(t/\sqrt v),\quad t\ge0,
\end{equation}
where $C$ is standard Cauchy (the ratio of independent standard normals); the zero denominator event has probability zero. This law holds conditional on the past and angle even for the arbitrary common gain. The innovations in the ratios are fresh. The notation $X,Z_{\rm ref}$ for unit-gain normalized samples is used for the lower bounds; the ratio itself is unchanged by gain or normalization.

A predetermined design chooses its whole list of angles before any outcome is observed; a randomized list can depend on a seed independent of the state and fresh draws. Offline processing may be arbitrary. Adaptive designs choose each angle using previous raw pairs and such a seed. The decisions may use all raw data, not just ratios. A hard cap $N$ bounds the number of pairs for every trajectory, not merely in expectation. Shorter experiments can be padded to exactly $N$ without changing the decision; for predetermined designs the padded list is also predetermined. One trial counts one signal/reference pair, not two trials or an angle change. All randomization may be sampled in the initial seed.

Fix $\alpha,\beta>0$, $\alpha+\beta<1$, independently of $r$, and set $\gamma=1-\alpha-\beta$. A successful test has
\begin{equation}\label{eq:errors}
\sup_{\text{fixed classical null},\,\text{gains}}\Pp(\text{reject null})\le\alpha,\qquad
\sup_{\phi,\,\text{gains}}\Pp_1(\text{accept null})\le\beta.
\end{equation}
Write $N^*_{\rm pre}(r,\eta)$ and $N^*_{\rm ad}(r,\eta)$ for the minimum hard integer caps over the respective classes.
\begin{theorem}\label{thm:main}
For every fixed error pair as above and every fixed compact efficiency window as above, there exist positive finite $c_1,C_1,c_2,C_2,r_0$ depending only on the errors and $\eta_{\min}$ such that for every $r\ge r_0$ and every known $\eta$ in that window,
\begin{equation}\label{eq:main}
c_1e^r\le N^*_{\rm pre}(r,\eta)\le C_1e^r,\qquad
c_2r\le N^*_{\rm ad}(r,\eta)\le C_2r.
\end{equation}
The lower bounds hold for arbitrary raw-data decisions and randomized angle policies with the indicated hard cap. The upper bounds satisfy \eqref{eq:errors} using only gain-invariant ratios. Neither leading minimax constants nor optimality among general POVMs are asserted.
\end{theorem}
For clarity, $a\ge\eta_{\min}$, $a\le1$, and for $r\ge1$, $D\ge (\eta_{\min}/2)e^{2r}$, while $D\le e^{2r}$. In particular $\epsilon\asymp e^{-r}$ uniformly. We prove all four inequalities below.

\section{Predetermined lower bound: averaged raw-data relative entropy}
For the legal null \eqref{eq:null} and the alternative at the same axis, the unit-gain relative entropy of one raw pair (null to alternative) equals the signal Gaussian relative entropy, since the independent reference cancels. For $t=(v_0-v_1)/v_1\ge0$,
\begin{equation}\label{eq:kl}
K(d)=\tfrac12(t-\log(1+t))\le \tfrac14t^2\le\frac{1}{4(a+4Dd^2/\pi^2)^2}.
\end{equation}
The first expression follows by integrating the normal log likelihood ratio. The first inequality follows by differentiating $t^2/2-t+\log(1+t)$, whose derivative is $t^2/(1+t)\ge0$; the last uses $1-a\le1$ and $\sin d\ge2d/\pi$ on $[0,\pi/2]$. In both models mix the axis uniformly on $[0,\pi)$ independently of the initial seed. For each fixed angle the distance has density $2/\pi$ on $[0,\pi/2]$. Therefore
\begin{align}
\E_\phi K(d)&\le \frac{2}{\pi}\int_0^\infty\frac{\mathrm dx}{4(a+4Dx^2/\pi^2)^2}
=\frac{\pi}{16a^{3/2}\sqrt D}.\label{eq:avg}
\end{align}
Here $\int_0^\infty(1+y^2)^{-2}\mathrm dy=\pi/4$ by $y=\tan u$. Append the seed and true axis to both observation laws for the comparison only. The joint relative entropy chain rule conditional on seed and axis, followed by the uniform average, bounds the $N$-trial joint relative entropy by $N\pi/(16a^{3/2}\sqrt D)$. The predetermined angles may depend on the seed but not on the axis or data. The physical transcript is obtained by discarding the axis, so its total variation is no greater than the joint total variation. Use $\TV(P,Q)=\sup_A|P(A)-Q(A)|$ and Pinsker's inequality $\TV\le\sqrt{\KL(P\Vert Q)/2}$. For completeness the latter follows by data processing to a binary event and the binary relative entropy's second derivative in the first probability, $1/[p(1-p)]\ge4$, then taking the supremum; endpoints follow by limits. The rejection event in \eqref{eq:errors} separates the mixed probabilities by at least $\gamma$. Hence
\begin{equation}\label{eq:prelow}
N\ge \frac{32\gamma^2 a^{3/2}\sqrt D}{\pi}\ge \frac{32\gamma^2\eta_{\min}^2}{\pi\sqrt2}e^r\qquad(r\ge1).
\end{equation}
This is an averaged joint raw-data bound, not a pointwise Cram\'er--Rao bound. It does not extend by the same averaging step to adaptive designs.

\section{Held-out vacuum-floor test and predetermined upper bound}
\subsection{A fixed-angle certificate}
Let $q=1-\eta/4$, $p_q=F_q(1)>1/2$, $\Delta_p=p_q-1/2$. At a chosen angle take $n$ fresh pairs and reject the null if the empirical mean of $\ind_{\{W<1\}}$ is at least $1/2+\Delta_p/2$. Under every null the success probability is at most $1/2$; if $v_1\le q$, it is at least $p_q$. Hoeffding's inequality gives each relevant one-sided error at most $\exp(-n\Delta_p^2/2)$; for $0<u<1$ take
\begin{equation}\label{eq:n}
n(u)=\left\lceil\frac{2\log(1/u)}{\Delta_p^2}\right\rceil.
\end{equation}
Throughout, the Bernoulli tail bound used is $\exp(-2m b^2)$ for a deviation $b$ from the mean on $m$ independent Bernoulli draws. It also holds given a localization history: by \eqref{eq:ratio} the fresh conditional ratio law is fixed at the selected angles despite predictable gain. The bound follows from the exponential Markov inequality since a centered Bernoulli log moment generating function has second derivative a tilted Bernoulli variance at most $1/4$, yielding $\log\E e^{s(Z-\E Z)}\le s^2/8$, followed by optimization. For a list of $K$ angles selected before their fresh certificates, test all and reject if any rejects, with $u\le\alpha/K$; the conditional union bound controls type I, and one good angle gives type II at most $u$ conditional on good localization. No reuse of localization samples is needed.

\subsection{Grid search with summable false localization probabilities}
For large $r$ assume $a\le1-\eta/2$ and set $h=\sqrt{\eta/(8D)}\le\pi$, $M=\lceil\pi/h\rceil$. The equally spaced grid on the angle circle has spacing $H=\pi/M\in[h/2,h]$. A nearest point is within $h/2$ of $\phi$ and thus has
\begin{equation}
v_1\le a+D(h/2)^2\le 1-15\eta/32=:q_{\rm near}<q.
\end{equation}
Preallocate $m$ odd localization pairs and $n$ certification pairs at every grid point, with all angles and repetitions predetermined. Collect all localization blocks before the certification blocks. Put $t_*=(\sqrt{q_{\rm near}}+\sqrt q)/2$. Select the first point in grid order whose localization median is at most $t_*$, or accept the null if there is none. Use only the independent held-out certificate at that point (all blocks may still be acquired), with $u=\min(\alpha,\beta/2)$. Conditional on all localization data used by the procedure, the selected certificate has type I at most $u$ under any null. There is no factor $M$ in this bound.

For the alternative, put $b_{\rm near}=F_{q_{\rm near}}(t_*)-1/2>0$ and $b_{\rm bad}=1/2-F_q(t_*)>0$. A nearest point fails the median threshold with probability at most $e^{-2mb_{\rm near}^2}$. Call points with $v_1>q$ bad; each passes with probability at most $e^{-2mb_{\rm bad}^2}$. A direct union bound over all $M$ such points is too costly. Instead use shells $kh/2\le d<(k+1)h/2$, $k=0,1,\ldots$, assigning any endpoint consistently. Each shell contains at most four grid points because it is the union of at most two arcs of length at most $h/2$ and $H\ge h/2$. For $k\ge1$,
\begin{equation}
v_1\ge D(2d/\pi)^2\ge \frac{\eta k^2}{8\pi^2},\qquad
F_{v_1}(t_*)\le \frac{A}{k},\qquad A=2t_*\sqrt{8/\eta}.
\end{equation}
For $k\ge K_0=\lceil\max(2,8A)\rceil$ and odd $m\ge5$, the binomial majority probability is bounded by
\begin{equation}
2^m(A/k)^{(m+1)/2}\le (4A/k)^{m/2}\le (4A/k)^2.
\end{equation}
The bound uses $A/k\le1$, with a summable majorant independent of $r$ and $\phi$. Choose an integer $J\ge K_0$, $J>1$, with $4(4A)^2/(J-1)\le\beta/8$. All shells $k\ge J$ then have total bad-pass probability at most $\beta/8$, since $\sum_{k\ge J}k^{-2}\le1/(J-1)$. Choose odd $m\ge5$ large enough that
\begin{equation}
4J e^{-2mb_{\rm bad}^2}\le\beta/8,\qquad e^{-2mb_{\rm near}^2}\le\beta/4.
\end{equation}
The first $J$ shells contribute at most $\beta/8$ to false localization. Thus the chance of not selecting a good point is bounded by a nearest-point miss plus any bad pass, at most $\beta/4+\beta/8+\beta/8=\beta/2$. Adding the held-out error $u\le\beta/2$ proves \eqref{eq:errors}. The hard cap is exactly $M(m+n(u))=O(e^r)$: both separations $b_{\rm near},b_{\rm bad}$ are positive continuous functions of the known compact-window efficiency, and $A$ is bounded, so fixed repetitions suffice uniformly. Offline selection is not adaptive angle choice.

\section{Adaptive upper bound: fractional contraction with deterministic cap}
A union bound on the failure probabilities of order $r$ localization stages would be wasteful. Instead we allow bad stages and control the expected square root of the angular distance. Start at $\theta_0=0$. At each stage take a fixed odd number $m_0\ge5$ of fresh localization pairs at the current angle $\theta$, form the median $Y$ of $W$, and put
\begin{equation}\label{eq:step}
s=\arcsin\bigl(\min(1,Y/\sqrt D)\bigr),\qquad \theta_{\rm next}=\theta\pm s\pmod\pi,
\end{equation}
with an independent fair sign, independent also of the median. Under the alternative, condition on the past and $\phi$ and write $Y=\sqrt{v_1}U$, where $U$ is the median of $m_0$ independent absolute standard Cauchys with median one. Thus
\[
s=\arcsin\bigl(\min(1,U\sqrt{\sin^2 d+\epsilon^2})\bigr).
\]
For $x\ge8$, $\Pp(|C|>x)\le2/(\pi x)$. The binomial majority bound implies
\[
\Pp(U>x)\le2^{m_0}(2/(\pi x))^{(m_0+1)/2}\le (8/(\pi x))^2,
\]
so $\E U\le8+8/\pi^2<9$. Define the event $\mathcal H=\{|U-1|\le0.005\}$ and the positive constant
\[
b=\min\{F_1(1.005)-1/2,\ 1/2-F_1(0.995)\}.
\]
Choose $m_0$ odd and large enough that $2e^{-2m_0b^2}\le0.04^2/19$, which by the Bernoulli bound controls $\Pp(\mathcal H^c)$.

\begin{lemma}[Uniform fractional contraction]\label{lem:contract}
For the alternative and each current distance $d$, the step \eqref{eq:step} satisfies
\begin{equation}\label{eq:contract}
\E[\sqrt{d_{\rm next}}\mid\text{past},\phi]\le0.95\sqrt d+30\sqrt\epsilon.
\end{equation}
\end{lemma}
\begin{proof}
Suppose first $d\ge50\epsilon$. On $\mathcal H$ the effective multiplier $c=U\sqrt{1+\epsilon^2/\sin^2d}$ satisfies
\[
0.995\le c\le1.005\sqrt{1+(\pi/100)^2},\qquad
\cos(\pi/16)<0.995,\quad 1.005\sqrt{1+(\pi/100)^2}<\sec(\pi/18).
\]
The first bound uses $\sin d\ge2d/\pi$. The function $x\cot x$ decreases on $(0,\pi)$ (its derivative is $(\sin x\cos x-x)/\sin^2 x<0$). By logarithmic differentiation, $\sin(7d/8)/\sin d$ increases on $(0,\pi/2]$ to $\cos(\pi/16)$, while $\sin(9d/8)/\sin d$ decreases on $(0,4\pi/9]$ to $\sec(\pi/18)$. It follows that $7d/8\le s\le9d/8$: for the latter inequality when $d\ge4\pi/9$ use $s\le\pi/2$, otherwise compare the sine values, which cannot be invalidated by clipping. The lower bound also survives clipping. These inequalities include the antipodal distance $\pi/2$.

One sign moves toward the axis along a shortest arc, with new distance at most $|d-s|$; the opposite sign gives distance at most $d+s$, since wrapping can only decrease these bounds. Averaging the independent sign on $\mathcal H$, the contribution to the conditional square-root moment is at most
\[
\frac{\sqrt{1/8}+\sqrt{17/8}}{2}\sqrt d<0.906\sqrt d.
\]
Globally $\arcsin(\min(1,x))\le\pi x/2$ for $x\ge0$, by convexity of arcsine on $[0,1]$ and the trivial clipped bound above one. Consequently $s\le(\pi/2)U(d+\epsilon)$. For $d\ge50\epsilon$ this gives $d_{\rm next}\le d(1+2U)$, since $(\pi/2)(51/50)<2$. The contribution on $\mathcal H^c$, by Cauchy--Schwarz without any independence from that event, is bounded by
\[
\sqrt d\,\sqrt{(1+2\E U)\Pp(\mathcal H^c)}\le0.04\sqrt d.
\]
Together these give a coefficient less than $0.95$. If $d<50\epsilon$, Jensen's inequality gives
\[
\E\sqrt{d_{\rm next}}\le\sqrt{\E d_{\rm next}}
\le\sqrt{(50+(\pi/2)51\cdot9)\epsilon}<30\sqrt\epsilon.
\]
The bounds prove \eqref{eq:contract} in both cases.
\end{proof}

Iterating Lemma~\ref{lem:contract}, the geometric sum yields
\[
\E\sqrt{d_T}\le0.95^T\sqrt{\pi/2}+600\sqrt\epsilon.
\]
Choose the deterministic number of stages
\begin{equation}\label{eq:T}
T=\max\left(0,\left\lceil\frac{\log(\sqrt{\pi/2}/\sqrt\epsilon)}{-\log(0.95)}\right\rceil\right)=O(r).
\end{equation}
Then $\E\sqrt{d_T}\le601\sqrt\epsilon$. With $R=(1202/\beta)^2$, Markov's inequality gives $\Pp(d_T>R\epsilon)\le601/\sqrt R=\beta/2$.

Use a lifted real interval $[\theta_T-R\epsilon,\theta_T+R\epsilon]$ and take an endpoint-including equally spaced mesh of
\[
K=\lceil2R\epsilon/h\rceil+1
\]
points, with $h$ as in the predetermined grid. Reduce the angles modulo $\pi$, allowing repeated angles. On $d_T\le R\epsilon$, a lift of $\phi$ lies in the interval and is within $h/2$ of a mesh point, so that point has $v_1\le q_{\rm near}$. The number of mesh points is bounded independent of $r$, since $\epsilon/h=\sqrt{8a/\eta}\le\sqrt{8/\eta_{\min}}$. At all $K$ points use fresh blocks \eqref{eq:n} with $u=\min(\alpha/K,\beta/2)$, and reject if any reject. Conditional on the entire localization history under any null, the union bound gives type I at most $Ku\le\alpha$; contraction under the null is not required. Under the alternative, failure to localize costs at most $\beta/2$ and the good-point block costs at most $\beta/2$. The exact hard cap is
\begin{equation}\label{eq:adup}
Tm_0+Kn(u)=O(r).
\end{equation}
There is no unbounded stopping rule, no stagewise union penalty, and no change of the physical squeezing strength. The final list is adaptive, but its size and repetitions are fixed by known parameters.

\section{Adaptive lower bound: exact interval posterior in an auxiliary experiment}
The raw broad-variance readings may contain substantial information about the unknown axis even far from it. We need to control where an arbitrary raw-data policy queries, not just the final angle estimate. Work at unit gain under the legal null \eqref{eq:null} with uniform axis. The auxiliary observations in this section are used only to bound the null trajectory; they are not physical measurements and are not appended to the alternative in the later relative entropy argument.

\subsection{Likelihood-height and component augmentation}
Represent the angle on a fixed real cut $[0,\pi)$, without merging its endpoints. Let the enhanced past $\mathcal G_{j-1}$ contain the initial random seed, ordinary raw pairs, earlier height variables and component labels. Initially $\phi$ is uniform on $I_0=[0,\pi]$ conditional on the seed (endpoints have zero mass). Suppose the conditional prior is uniform on a real interval $I$ of length $L>0$. The next angle is fixed conditional on $\mathcal G_{j-1}$ because the physical policy uses only ordinary past and seed. For $u\in I$ the signal density is
\[
f_u(x)=\frac{1}{\sqrt{2\pi v_0(\theta,u)}}\exp\left(-\frac{x^2}{2v_0(\theta,u)}\right).
\]
After drawing $X$ at the true axis, generate a fresh independent $V\sim\mathrm{Unif}(0,1)$ and reveal $H_y=f_\phi(X)V$. This is a uniform height \emph{conditional} on the observed signal and true axis, not a uniform absolute height. The conditional joint density in $(u,x,y,z_{\rm ref})$ is exactly
\begin{equation}\label{eq:joint}
\frac{1}{L}\ind_{\{u\in I\}}\ind_{\{0<y<f_u(x)\}}g(z_{\rm ref}),
\end{equation}
where $g$ is the standard normal reference density. The factor $f_u(x)$ has canceled the reciprocal conditional height density. Thus conditional on $(X,H_y,Z_{\rm ref})$, the axis is uniform on $S=I\cap\{u:f_u(X)\ge H_y\}$ up to null sets. Reveal also which connected real interval component of $S$ contains $\phi$. The set has finitely many interval components: as a function of $v\ge1$, the derivative of $\log f$ is $(x^2-v)/(2v^2)$, so its superlevel set in variance is an interval, and the sinusoidal variance on the real cut has a finite union of interval preimages. Intersecting with $I$ preserves this property. Conditional component masses are proportional to their lengths; singletons and endpoints have zero conditional mass. A label may be chosen measurably in left-to-right order of components, determined by the continuous superlevel set. For the sampled height $H_y<f_\phi(X)$ almost surely; a nonzero-length neighborhood in $I$ therefore exists by continuity. On conditioning also on the component label, the posterior density is exactly $\ind_{I'}/|I'|$ on that component $I'\subset I$.

These statements follow by disintegration of \eqref{eq:joint} at almost every value of the new variables. Equal-level boundaries have zero mass in the joint integration over height, and the finite component label is taken on the real cut, not a circular interval across it. Inductively, conditional on the enhanced history $\mathcal G_j$, the posterior for $\phi$ is uniform on a random nested real interval $I_j$ of length $L_j>0$. All new auxiliary variables depend only on previous or current draws and fresh independent uniforms; hence future fresh innovations remain valid conditional on axis and enhanced past. Because the ordinary policy ignores the new variables, its marginal law is unchanged. The ordinary posterior need not be uniform.

\subsection{Uniform bound on expected logarithmic shrinkage}
\begin{lemma}\label{lem:shrink}
For any stage under this augmented null law,
\begin{equation}\label{eq:shrink}
\E[\log(L_{j-1}/L_j)\mid\mathcal G_{j-1}]\le C_0,\qquad C_0=\log64+2.
\end{equation}
This bound does not depend on the axis-query angle, ellipse variance $B$, or interval position or length.
\end{lemma}
\begin{proof}
Write $I=I_{j-1}$, $L=L_{j-1}$, $I'=I_j$, $L'=L_j$, and $d=d(\theta,\phi)>0$ almost surely conditional on the enhanced past. Given the true axis and enhanced past, $z=X/\sqrt{v_0(\theta,\phi)}$ is standard normal and $w=1-V$ is an independent uniform random variable on $(0,1)$. Define
\[
h_0=\frac{\min(L,d)w}{16(1+z^2)}\in(0,\min(L,d)/16].
\]
For $u\in I$ with $|u-\phi|\le h_0$, the real segment from $\phi$ to $u$ remains at circular distance at least $d/2$ from $\theta$ by the Lipschitz property of the metric. The logarithmic variance is smooth and $\pi$-periodic, with
\[
|\partial_u\log v_0(\theta,u)|=\frac{2(B-1)|\sin(u-\theta)\cos(u-\theta)|}{1+(B-1)\sin^2(u-\theta)}
\le2|\cot d(\theta,u)|\le\frac{2}{d(\theta,u)}.
\]
This includes the antipode by continuity; the singular bound at distance zero is never needed. Thus $\lambda=\log(v_0(\theta,u)/v_0(\theta,\phi))$ obeys $|\lambda|\le4h_0/d\le1/4$. The exact likelihood difference at the observed $X$ satisfies
\[
\log(f_u(X)/f_\phi(X))=-\lambda/2-z^2(e^{-\lambda}-1)/2.
\]
Since $|e^{-\lambda}-1|\le e^{1/4}|\lambda|$ and $e^{1/4}<4/3$, its absolute value is at most $4(1+z^2)h_0/d\le w/4$. Meanwhile $\log V=\log(1-w)\le-w$. Every point in the entire segment therefore has likelihood above $H_y$, not merely its endpoint. Hence $I\cap[\phi-h_0,\phi+h_0]$ lies in the same real component $I'$, and has length at least $h_0$ even if clipped at an endpoint. It follows that
\begin{equation}\label{eq:logshrink}
0\le\log(L/L')\le\log16-\log w+\log(1+z^2)+\log_+(L/d),
\end{equation}
where $\log_+x=\max(0,\log x)$.
Conditional on $\mathcal G_{j-1}$ the axis is uniform on $I$; the real-cut length of a circular ball of radius $Le^{-t}$ is at most $2Le^{-t}$, including wrap and the trivial case of large radii. Thus
\[
\Pp(\log_+(L/d)>t\mid\mathcal G_{j-1})\le\min(1,2e^{-t}),\quad t\ge0.
\]
Integrating gives at most $\log2+1$. The two remaining expected terms in \eqref{eq:logshrink} are $\E[-\log w]=1$ and $\E\log(1+z^2)\le\log2$ by Jensen. This proves \eqref{eq:shrink} with $C_0=\log16+2\log2+2$.
\end{proof}
Telescoping the nonnegative increments yields $\E\log(\pi/L_N)\le C_0 N$. This is an interval-length estimate in a more informative experiment, not a uniform single-shot mutual information bound for general ordinary posteriors.

\subsection{Full-trajectory hitting bound}
Fix $0<\delta<\ell<\pi$ and define $\mathcal A_N$ to be the event that any of the $N$ queries has $d(\theta_j,\phi)<\delta$. For each query, on histories $L_{j-1}\ge\ell$, its conditional hit probability is at most $2\delta/\ell$ by the exact uniform posterior. If any $L_{j-1}<\ell$, nesting implies $L_N<\ell$ in the original padded policy with all $N$ queries still executed. Markov's inequality gives $\Pp(L_N<\ell)\le C_0N/\log(\pi/\ell)$. A union bound on the large-interval hits therefore proves
\begin{equation}\label{eq:hit}
\Pp_0(\mathcal A_N)\le \frac{C_0N}{\log(\pi/\ell)}+\frac{2N\delta}{\ell}.
\end{equation}
No conditioning on previous non-hits has been used, which would change the posterior. The event is a function of the ordinary transcript and axis, so the marginal identity transfers \eqref{eq:hit} to the actual null. This controls the whole adaptive path, not just its terminal angle.

\section{Stopped joint relative entropy and the adaptive lower bound}
Let $P_0,P_1$ be the joint ordinary unit-gain laws including the true uniform axis and initial seed. Uniform risks imply their rejection probabilities differ by at least $\gamma$. For analysis only construct stopped versions $P_0^{\rm st},P_1^{\rm st}$: run the padded ordinary policy, inspect the planned next query, and stop \emph{before} taking the pair if $d<\delta$. Record a stop flag and pad with a fixed symbol. This rule is the same deterministic function of the appended axis, seed and ordinary past under both laws. It does not provide the actual policy with axis information. The heights and component labels are not included in these stopped laws.

The joint prior is identical and all action, stop and padding kernels conditional on the joint history are identical. Only observations at executed queries contribute to the chain rule for relative entropy. For $d\ge\delta$, \eqref{eq:kl} gives $K(d)\le\pi^4/(64D^2\delta^4)$. The reference again contributes zero. Consequently
\begin{align}
\KL(P_0^{\rm st}\Vert P_1^{\rm st})&\le \frac{N\pi^4}{64D^2\delta^4},\\
V_{\rm st}:=\TV(P_0^{\rm st},P_1^{\rm st})&\le\sqrt{\frac{N\pi^4}{128D^2\delta^4}}.\label{eq:stopkl}
\end{align}
The factor $N$ bounds the number of actual executed queries along every null path. For each hypothesis couple its ordinary law and its own stopped law by truncating exactly at the first hit. An event $A$ of an ordinary joint transcript is recoverable on no-stop; on the stopped transcript define $A'$ to equal that event on no-stop and be false otherwise. Then
\[
|P_0(A)-P_1(A)|\le V_{\rm st}+P_0(\mathcal A_N)+P_1(\mathcal A_N).
\]
Because $\mathcal A_N$ is represented by the stop flag in the stopped experiment, $P_1(\mathcal A_N)\le P_0(\mathcal A_N)+V_{\rm st}$. Taking the supremum and substituting \eqref{eq:hit} gives the finite-budget comparison
\begin{equation}\label{eq:tv}
\TV(P_0,P_1)\le \frac{2C_0 N}{\log(\pi/\ell)}+\frac{4N\delta}{\ell}
+2\sqrt{\frac{N\pi^4}{128D^2\delta^4}}.
\end{equation}
In particular the alternative hit probability is not assumed small independently, and the same bound holds for the observed marginal by data processing.

Take $\ell=e^{-r/2}$, $\delta=e^{-3r/4}$. If $N\le cr$ and $r\ge1$, \eqref{eq:tv} and $D\ge(\eta_{\min}/2)e^{2r}$ imply
\begin{equation}\label{eq:tvfinal}
\TV(P_0,P_1)\le4C_0c+4cr e^{-r/4}+\frac{\pi^2\sqrt{cr}}{\sqrt8\,\eta_{\min}}e^{-r/2}.
\end{equation}
For $c=\gamma/(8C_0)$ the first term is $\gamma/2$ and the last two vanish uniformly as $r\to\infty$. For sufficiently large $r$, the right side is strictly less than $\gamma$, contradicting \eqref{eq:errors}. Thus $N^*_{\rm ad}>\gamma r/(8C_0)$ for all sufficiently large $r$, uniformly on the compact efficiency window. Unit gain was chosen because it is a legal gain trajectory, not because a physical test must assume unit gain. This completes the proof of Theorem~\ref{thm:main}.

\section{Explicit constants, reproducibility and physical scope}
\subsection{Illustrative conservative budgets}
For $\eta=0.6$ and $\alpha=\beta=0.1$ we have $\gamma=0.8$, $C_0\simeq6.158883$, and $\gamma/(8C_0)\simeq0.0162367$. The leading coefficient of the explicit lower bound \eqref{eq:prelow} at this efficiency is $32\gamma^2(0.4)^{3/2}\sqrt{0.6}/\pi\simeq1.28$; it is not an asserted sharp leading minimax coefficient. Direct evaluation of the sufficient Hoeffding inequality for the stage size yields the odd $m_0=1{,}998{,}757$. The localization radius constant is $R=144{,}480{,}400$, and for large $r$ the final mesh size is about $6.67\times10^8$. The explicit finite budgets in Table~\ref{tab:budget} are numerical evaluations of the analytical formulas, not Monte Carlo measurements or optimized resources. The diagnostic stopped-TV column uses $N=\lfloor\gamma r/(8C_0)\rfloor$ and \eqref{eq:tv}; zero means this integer is zero, not that a positive budget has zero TV.

\begin{table}[htbp]
\centering
\caption{Illustrative paired-trial bounds for $\eta=0.6$, $\alpha=\beta=0.1$. Rounded diagnostic values; each lower column entry is an analytic bound evaluated numerically. The final column is an upper bound on joint TV at the indicated lower-budget scale, not a measured TV.}\label{tab:budget}
\small
\begin{tabular}{rrrrr}
\toprule
$r$ & Predetermined lower & Predetermined upper & Adaptive upper & TV bound\\
\midrule
2 & $9.829$ & $4.081\times10^6$ & $4.587\times10^{13}$ & 0\\
8 & $3.808\times10^3$ & $1.638\times10^9$ & $4.523\times10^{13}$ & 0\\
32 & $1.009\times10^{14}$ & $4.339\times10^{19}$ & $4.523\times10^{13}$ & 0\\
64 & $7.965\times10^{27}$ & $3.426\times10^{33}$ & $4.523\times10^{13}$ & 0.371636\\
256 & $1.931\times10^{111}$ & $8.305\times10^{116}$ & $4.523\times10^{13}$ & 0.381518\\
\bottomrule
\end{tabular}
\end{table}

In particular the conservative final certification alone is about $4.52\times10^{13}$ pairs. That scale does \emph{not} show apparatus feasibility or a useful engineering budget at moderate squeezing. The result counts samples, not the time or cost of an angle adjustment, phase resolution, gain dynamic range, or energy. The fixed exact reference matching and ability to resolve angles of order $e^{-r}$ are substantive assumptions. We have not optimized any order constants.

\subsection{Independent exact diagnostics}
Two deterministic companion scripts accompany the manuscript. The first evaluates the geometry, median tail constants, 31,928 layer-cake local probes, averaged-KL quadrature and finite-budget formulas. Its floating-point probes are useful stress diagnostics, not certified quadrature or a proof. The independent second script uses only exact rational arithmetic for the following checks. We give the reasoning as well so that the manuscript does not depend on running either program.

For the geometry in Lemma~\ref{lem:contract}, use $3<\pi<22/7$ and the alternating bound $\cos x\le C(x)=1-x^2/2+x^4/24$ for the small positive arguments. Monotonicity of cosine, and rational substitution, give
\begin{align*}
C(3/16)&<199/200,\\
(201/200)^2(1+((22/7)/100)^2)C(3/18)^2&<1.
\end{align*}
These prove the strict multiplier bounds. In addition, $(354/1000)^2>1/8$, $(1458/1000)^2>17/8$, and $(354+1458)/2000+4/100<95/100$. The moment constants follow from $8+8/9<9$, $50+(22/7)51\cdot9/2<900$ and $(22/7)(51/50)/2<2$. For the log-density bound in Lemma~\ref{lem:shrink}, the series for $e^{1/4}$ is bounded strictly above by the geometric sum $4/3$; $(1/2)(4/3)4<4$ gives the coefficient used in the thickness estimate.

A purely rational alternative stage size is $m_0=2{,}300{,}001$: by differentiating $F_1(x)$, both differences defining $b$ are at least
\[
b_* = \frac{(1/200)\,2}{(22/7)(1+(201/200)^2)}.
\]
The exact checks are $2m_0b_*^2>11$ and $\sum_{k=0}^{14}11^k/k!>2\cdot19/(0.04)^2$. Thus $2e^{-2m_0b^2}<0.04^2/19$. This gives an exact conservative replacement for the smaller numerical stage size; it does not claim minimality.

For an independent exact component check let $B=4$, $\theta=0$, $|x|\le1$, and consider a superlevel at the Gaussian density with variance $7/4$. The density decreases with variance on $[1,4]$, and $1+3\sin^2(\pi/6)=7/4$. The superlevel on the real cut is $[0,\pi/6]\cup[5\pi/6,\pi]$, with component lengths $\pi/6$ and equal conditional mass. Truncate the prior to $[\pi/12,11\pi/12]$. Each clipped component has length $\pi/12$, each still has half the conditional mass, and the length shrink factor is $10$. This particular threshold illustrates the exact real-cut geometry; the random-height posterior assertion itself follows from the density disintegration, not a single diagnostic example. The second script also checks the probability arithmetic $\beta/8+\beta/8+\beta/4+\beta/2=\beta$ and $V_{\rm st}+p_0+(p_0+V_{\rm st})=2p_0+2V_{\rm st}$ using rational values.

The source and PDF, unchanged numerical and independent rational checkers, a standalone diagnostic runner, and a SHA-256 manifest are sufficient to reproduce the public mathematical and numerical content. The numerical checker's separate historical input authentication requires its original archive, which is not needed for these results and is not distributed here. The runner invokes the same unmodified diagnostic functions without that archive. No proof inference relies on floating-point equality, and the exact checks supplement rather than replace the analytical argument.

\subsection{Interpretation and limitations}
There are two statistical advantages of adaptation here: localization at a fixed confidence using a multiplicative angular-distance search, and a final conditional floor test whose number of angles stays bounded with $r$. The lower bound establishes a logarithmic cost in the inverse angular scale, including for policies that exploit the raw signals and the independent reference rather than invariant ratios. It does not kill the phase information in broad measurements by assuming the phase remains uniform in the ordinary posterior. The enhanced uniform-interval posterior and stopped relative entropy are essential to the proof of the full-path bound.

The result is confined to fixed known $r$ and loss in a compact subinterval of $(0,1)$; the errors are fixed and satisfy the quantifiers in \eqref{eq:errors}. We do not extend to perfect efficiency, vanishing efficiency, varying error targets, non-Gaussian hypotheses, correlated pairs, gain mismatch, systematic offsets, jitter, finite detector resolution, unknown loss, heterodyne, collective measurements, or arbitrary POVMs. The exact paired reference differs from a separately calibrated vacuum record and from correlated or imperfectly matched reference measurements. The theorem is a distinction between two homodyne information contracts rather than a quantum metrology efficiency claim. Within this ideal experiment, the answer to the title question is affirmative: the hard minimax cost changes from exponential in $r$ to linear in $r$.

\section*{Use of AI}
This work was developed under the author's direction with extensive assistance from generative AI in mathematical research and manuscript preparation. The AI assistant contributed to the mathematical arguments and drafted most of the manuscript.

\end{document}